\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Deleted neighbourhoods of smooth open n-folds realize Hua's Hodge box minus two half-open edges for n <= i <= 2n-2},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\K}{\mathbf K}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\D}{\mathbb D}
\newcommand{\perH}{{}^p\!\mathcal H}
\newcommand{\ptau}{{}^p\!\tau}
\newcommand{\trdeg}{\operatorname{trdeg}}
\title{Deleted neighbourhoods of smooth open \(n\)-folds realize Hua's Hodge box minus two half-open edges for \(n\le i\le 2n-2\)}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle

\begin{abstract}
Let \(j:X\hookrightarrow Y\) be a dense open immersion with \(X\) smooth of dimension \(n\)
and \(y\in Y\setminus X\) a closed point. Over \(\C\), the possible
Hodge types of \((R^ij_*\Q)_y\) are the integer points of
\([\max(0,i-n+1),\min(i,n)]^2\) subject to one further rule.
For \(i\ge n\) and \(p+q\le i\), both indices must be at least \(i-n+2\).
Over finite fields exactly the same rule characterizes rational pairs
of complementary Frobenius slopes with integral sum, allowing finite
extensions of the ground field. Without smoothness the full boxes
occur. We also give relative bounds in terms of the fibre and the
boundary of a smooth compactification or alteration.
\end{abstract}

\section{The possible pairs}

For a smooth dense open \(X\) in a complex \(n\)-dimensional variety
\(Y\), Michel Hua asks for bounds on the Hodge types of the cohomology
of \(X\) in a small ball about a boundary point \(y\), a relative form
and a Frobenius divisibility analogue
\cite[Part II, Problem 3, pp.~441--442]{Hua}. The question comes from
Grothendieck's Montpellier notes, folder~12, ff.~115--119. We determine
which individual types can occur as \(X,Y,y\) vary. Already in
dimension four the distinction between an isolated boundary point and
an arbitrary one affects the answer. At an isolated point, degree four
has weights at least five. At a point on a positive-dimensional
boundary, weight four can occur, but only in type \((2,2)\).

Varieties may be reducible and of mixed dimension.
Use Hua's notation \(H^i=(R^ij_*\Q_X)_y=H^i(X\cap B_y,\Q)\),
where \(j:X\hookrightarrow Y\) and \(B_y\) is a sufficiently small ball
in a local embedding. Give it the mixed Hodge structure of
\(H^i(i_y^*Rj_*\Q_X^H)\), with \(i_y\) the point inclusion. The constant
complex here is unshifted. A pair \((p,q)\) occurs if
\(\Gr_F^p\Gr_{p+q}^W H^i_{\C}\ne0\).

Over a finite field, fix a prime \(\ell\) different from the characteristic,
and take \(H^i=(R^ij_*\overline\Q_\ell)_{\bar y}\). Write
\(Q_y=\#\kappa(y)\). For an eigenvalue \(\alpha\) of geometric Frobenius
of weight \(w\) and any valuation above the characteristic normalized
by \(v(Q_y)=1\), use Deligne's pair
\[
             (p,q)=(v(\alpha),v(Q_y^w/\alpha))
                   =(v(\alpha),w-v(\alpha))
             \qquad\text{\cite[(3.3.7)]{Weil}.}
\]
The eigenvalues below are Weil numbers of integral weights. Complex
conjugation on algebraic numbers sends \(\alpha\) to \(Q_y^w/\alpha\).
Thus the pairs are symmetric on varying the valuation, just as Hodge
types are symmetric. In either theory a twist \((-r)\) adds \(r\)
to both coordinates. Write \(\K\) for the corresponding constant complex.

\begin{theorem}\label{main}
Fix \(n\ge1\) and \(i\ge0\). Let \(Y\) have dimension \(n\), let
\(X\) be dense and open, and take \(y\in Y\setminus X\) closed. Put
\[
         a=\max(0,i-n+1),\qquad b=\min(i,n).
\]
For smooth \(X\), the possible pairs in \(H^i\) are exactly
\begin{equation}\label{region}
   a\le p,q\le b,\qquad
   i\ge n\ \text{and}\ p+q\le i\ \Longrightarrow\ \min(p,q)\ge a+1.
\end{equation}
Take integer pairs over \(\C\) and rational pairs with integral sum
in the finite-field case. Each such pair occurs in the indicated
dimension and degree, over any prescribed finite field up to finite
extension in the second case. If \(X\) is allowed to be singular,
only the two interval conditions remain.
\end{theorem}

For \(n\le i\le2n-2\) one has \(a+n=i+1\). On the integer
lattice the extra rule removes precisely
\(\{a\}\times[a,n)\) and \([a,n)\times\{a\}\).
In degree \(2n-1\) only \((n,n)\) is left, and for \(i\ge2n\)
the group vanishes. The level \(\max|p-q|\) has sharp upper bound
\(b-a=\min(i,2n-1-i)\) through degree \(2n-1\). In the same range
the sharp upper weight is \(2b\), and for smooth \(X\) the sharp
lower weight is
\[
 \begin{cases}
 0 & (i<n),\\
 \min(i+1,\,2i-2n+4)& (i\ge n).
 \end{cases}
\]
Indeed the smallest sum above \(i\) for \(i\ge n\) occurs at \((a,n)\),
while sums at most \(i\) require both coordinates at least \(a+1\).

\begin{figure}[ht]
\centering
\setlength{\unitlength}{3.95mm}
\newcommand{\axes}{%
  \put(0,0){\vector(1,0){14}}\put(0,0){\vector(0,1){14}}
  \put(14.8,0){\makebox(0,0){\(p\)}}\put(0,14.8){\makebox(0,0){\(q\)}}
  \multiput(2,0)(2,0){6}{\line(0,-1){.25}}
  \multiput(0,2)(0,2){6}{\line(-1,0){.25}}
  \put(2,-1){\makebox(0,0){1}}\put(4,-1){\makebox(0,0){2}}
  \put(12,-1){\makebox(0,0){6}}
  \put(-1,2){\makebox(0,0){1}}\put(-1,4){\makebox(0,0){2}}
  \put(-1,12){\makebox(0,0){6}}}
\small
\begin{picture}(37,19)(-2,-3)
\axes
\multiput(2,2)(2,0){5}{\circle{.55}}
\multiput(2,4)(0,2){4}{\circle{.55}}
\multiput(4,4)(2,0){5}{\circle*{.55}}
\multiput(4,6)(2,0){5}{\circle*{.55}}
\multiput(4,8)(2,0){5}{\circle*{.55}}
\multiput(4,10)(2,0){5}{\circle*{.55}}
\multiput(4,12)(2,0){5}{\circle*{.55}}
\put(2,12){\circle*{.55}}\put(12,2){\circle*{.55}}
\put(6,-2.5){\makebox(0,0){Hodge types}}
\put(19,0){\axes}
\put(23,4){\circle*{.55}}
\put(23,6){\line(1,-1){2}}\put(23,8){\line(1,-1){4}}
\put(21,12){\line(1,-1){10}}\put(23,12){\line(1,-1){8}}
\put(25,12){\line(1,-1){6}}\put(27,12){\line(1,-1){4}}
\put(29,12){\line(1,-1){2}}\put(31,12){\circle*{.55}}
\put(25,-2.5){\makebox(0,0){Frobenius slopes}}
\end{picture}
\caption{Theorem~\ref{main} for \(n=i=6\). Filled points on the left
occur for smooth \(X\), open circles require allowing singular \(X\).
On the right take the two dots and the rational points on the closed
segments. The longest segment has weight \(7\). The truncation
of the lower diagonals is proved in Section~\ref{improvement}.}
\label{fig}
\end{figure}

\paragraph{Previous results and method.}
For a boundary consisting locally of the point, the link construction
and semipurity of Durfee and Saito
\cite[Prop.~2.11, \S3, Th.~4.1 and Cor.~4.2]{DS} give weights
\(\le i\) for \(i<n\) and \(>i\) for \(i\ge n\) in pure dimension \(n\).
Here one deletes the entire boundary within a ball about \emph{one}
point. A torus in affine space already gives weight \(2i\) in every
degree \(i\le n\). At the other end of the range the examples below
have weights \(\le i\) in degrees \(n\le i\le2n-4\).

Hua gives the normal crossings argument for the box and points out
the relevance of cones \cite[p.~442]{Hua}. For finite fields, Zheng's
direct image theorem and quasi-finite refinement already give the
box, even for singular \(X\)
\cite[Th.~2.5, Prop.~4.8 and Variante~5.1]{Zheng}. We detail the
comparison in Section~\ref{relative}. The extra condition in
\eqref{region} depends on \emph{both} the weight and the slopes or
Hodge indices. The issue is the image of the cohomology of a proper
fibre in the deleted neighbourhood. We remove its point-supported
summands and show that the remaining contributions in positive
perverse degree \(k\) have both indices at least \(k+1\).
For the converse, a normal crossings divisor over a product of curves
allows one to prescribe the second index when the first is below one.
Punctured cones then supply all the shifts needed in the theorem.

\paragraph{Acknowledgements.}
Michel Hua's Problem~3 \cite[pp.~441--442]{Hua} suggested the bounds.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} gave the interpolation, examples and vanishings for \(i=2n-2\), \(n\ge2\), and \((n,i)=(3,3)\), and proposed using strict supports.
GPT-6.3 Astra proved the general exclusion and realization results.
No human has checked the proofs.

\section{A relative bound}\label{relative}

Work with separated varieties of finite type over \(\C\) or a finite
field. We use reduced structures. For \(g:X\to S\) and a closed point
\(s\), put \(H_s^i(g)=H^i(i_s^*Rg_*\K_X)\), using a geometric stalk
in the finite-field case. Define
\[
 n=d_s(g)=
 \max_{s\in\overline{g(X_\nu)}}\dim X_\nu ,
\]
where \(X_\nu\) runs through the irreducible components of \(X\).
If the set is empty the stalk is zero. This is the source dimension
parameter on Grothendieck's f.~119 in the constant coefficient case.
Indeed for \(s\in\overline{\{g(x)\}}\) the sum of
\(\trdeg_{\kappa(g(x))}\kappa(x)\) and the dimension of
\(\overline{\{g(x)\}}\) at \(s\) equals \(\dim\overline{\{x\}}\)
by the dimension formula. Taking generic points gives the maximum.
This parameter can exceed \(\dim(X\times_S\operatorname{Spec}
\mathcal O_{S,s})\). For \(\mathbf G_m\hookrightarrow\A^1\) at zero,
the latter dimension is zero, whereas \(n=1\) and \(H^1_0=\K(-1)\).

We can shrink \(S\) around \(s\) so that \(\dim X=n\).
In the arithmetic case we can make finite extensions and choose
a lift of \(s\). Replacing Frobenius by a positive power, with the
corresponding change of residue cardinality, preserves weights and
normalized slopes. We may thus split the geometric components and
take \(s\) rational. We use proper base change, localization, duality
and smooth purity throughout, on the complex side in Saito's
category \cite[\S\S4.3--4.5]{SM}. At a point the mixed Hodge structures
on algebraic cohomology agree with Deligne's
\cite[Th.~4.2 and Cor.~4.3]{SMC}.
Subquotients and extensions introduce no new pairs, by strictness
or by the multiplicativity of characteristic polynomials.

First suppose \(X\) smooth. As in Hua's question, write \(g=fj\)
with \(j:X\hookrightarrow Y\) dense open and \(f:Y\to S\) proper.
Such a factorization always exists by Nagata compactification
\cite[Th.~38.33.8]{Stacks}. Use a proper map \(\pi:M\to Y\) from a
smooth variety, covering every component of \(Y\), with each
component of \(M\) finite \'etale over a dense open in the component
of \(Y\) it dominates. Require
the boundary
\(D=(M\setminus\pi^{-1}X)_{\red}=\bigcup_{\alpha}D_\alpha\)
to be a simple normal crossings divisor.
In particular a log resolution which is an isomorphism
over \(X\) works over \(\C\). In either theory de Jong's alteration
theorem \cite[Th.~4.1 and Rem.~4.2, p.~66]{dJ} gives such a model by
applying it to the component closures and their complements of \(X\).
Its source is quasi-projective, so the proper map to \(S\) is
projective in that case.

Write \(h=f\pi\), \(E=h^{-1}(s)_{\red}\), \(D_I=\bigcap_{\alpha\in I}
D_\alpha\), \(D_\varnothing=M\), and \(E_I=(E\cap D_I)_{\red}\).
The following quantities depend on the model. We put
\[
 \delta=\dim E,\quad c=\max_{E_I\ne\varnothing}|I|,
 \quad U=\min(n,\delta+c),\quad
 a_i=\max(0,i-\delta),\quad b_i=\min(i,U).
\]

\begin{proposition}\label{interpolate}
For every pair in \(H_s^i(g)\) there is an \(I\) with
\(E_I\ne\varnothing\) such that, writing \(r=|I|\) and \(m_I=\dim E_I\),
\begin{equation}\label{fine}
 \max(r,i-m_I)\le p,q\le\min(i,m_I+r),
 \qquad p+q\le i+r .
\end{equation}
Consequently \(H_s^i(g)=0\) for \(i>U+\delta\). Otherwise
\[
 a_i\le p,q\le b_i,\quad p+q\le i+c,\quad
 |p-q|\le\min(i,\delta,U+\delta-i).
\]
In weight \(w\) one also has
\(\lvert p-q\rvert\le\min(w-2a_i,2b_i-w)\).
\end{proposition}

\begin{proof}
First pass to \(X'=\pi^{-1}X\), writing \(\rho:X'\to X\).
The unit \(\K_X\to R\rho_*\K_{X'}\) splits. On smooth equidimensional
components of the same dimension, dualizing the unit and cancelling
the common twist and shift gives the trace. Its composite with the
unit is the degree over the finite \'etale locus, hence everywhere,
since an endomorphism of the constant sheaf on a connected component
is scalar. In the Hodge case use the faithful rational realization on
the heart after shifting by the dimension. Divide by the degree on
each component. We can therefore bound \(H_s^i(g)\) on the model.

Here is the normal crossings argument in a form that also identifies
the contribution of the empty intersection. For \(v:M\setminus D
\hookrightarrow M\), proper base change gives
\[
       H_s^i(g\rho)=H^i(E,(Rv_*\K_{X'})|_E).
\]
This group is built by extensions of subquotients of
\begin{equation}\label{terms}
                    H^{i-r}(E_I)(-r),\qquad r=|I|.
\end{equation}
More precisely the quotient by the image of \(H^i(E)\) uses only
\(r>0\). To see this, remove the components successively. On the
open \(V\) already obtained, deletion of a smooth divisor \(B\)
with inclusions \(u:V-B\hookrightarrow V\), \(z:B\hookrightarrow V\)
gives the purity triangle
\[
 \K_V\longrightarrow Ru_*\K_{V-B}
     \longrightarrow z_*\K_B(-1)[-1]\xrightarrow{+1}.
\]
Push to \(M\), restrict to \(E\) and take cohomology. For the last
term use the same construction on the new divisor in \(M\), with
the earlier divisors restricted to it. Transversality allows the
induction, and proper base change along the closed inclusions gives
the stated intersections. The composite of the first arrows is
restriction from \(M\), proving the assertion about the image.

For proper \(T\) of dimension \(m\), every pair in \(H^t(T)\) satisfies
\[
       \max(0,t-m)\le p,q\le\min(t,m),\qquad p+q\le t .
\]
These are Deligne's bounds \cite[Th.~8.2.4, pp.~38--39]{Hodge},
\cite[Cor.~3.3.4 and 3.3.8, pp.~206--207]{Weil}.
Applying them to \eqref{terms} proves \eqref{fine}.
Now \(m_I\le\min(\delta,n-r)\), so \(m_I+r\le U\) and \(i-\delta\le U\).
The level bounds follow by subtracting endpoints and using \(p+q=w\).
\end{proof}

For a proper \(g\) with fibre dimension \(d\), proper base change
itself gives the preceding bounds for \(T=X_s\), even for singular
\(X\). To see the interpolation for a smooth source, take an abelian
\(d\)-fold \(A\) and
\[
 A\times\mathbf G_m^c\ \hookrightarrow\
 A\times\A^c\ \longrightarrow\ \A^c,\qquad s=0.
\]
Here \(\delta=d\), \(U=d+c\) and the stalk is
\(\bigoplus_r H^{i-r}(A)(-r)^{\oplus\binom cr}\), by the product
formula. Over \(\C\), \(H^t(A)\) has all the types of sum \(t\)
with both indices between \(0\) and \(d\). Taking
\(r=\min(c,\max(0,i-d))\) shows that the two opposite corners
\((a_i,b_i),(b_i,a_i)\) occur in every degree \(0\le i\le2d+c\).
For a proper family, even the case of an elliptic curve over a point
requires level \(d=1\) in degree one.

\begin{corollary}\label{elementary}
For arbitrary \(X\), every pair in \(H_s^i(g)\) satisfies
\[
             \max(0,i-n)\le p,q\le\min(i,n).
\]
The lower endpoint improves to \(\max(0,i-n+1)\) if
\(\dim X_s<n\), including the case of an empty fibre.
\end{corollary}

\begin{proof}
For smooth \(X\) apply Proposition~\ref{interpolate}. If
\(\dim X_s<n\), no \(n\)-dimensional component of \(M\) can map
entirely to \(s\), since it dominates an \(n\)-dimensional component
closure. Thus \(\delta\le n-1\).

For singular \(X\), taking a smooth dense open introduces extension
by zero in addition to the ordinary direct image. We explain how to
keep the improved bound in this step, even for nonempty fibres.

Let \(N\) be smooth, and \(B,C\) reduced divisors without common
components, with \(B+C\) simple normal crossings. Write \(L_N\)
for the constant sheaf on \(N-C\) extended by zero to \(N\).
On any intersection \(T\) of components of \(B\), use \(L_T\)
with the analogous meaning. For a component \(z:T\hookrightarrow N\)
of \(B\), the canonical map
\[
 z^*L_N\otimes z^!\K_N\longrightarrow z^!L_N
\]
is an isomorphism. Indeed the assertion is local. In normal
crossings coordinates \(T\) is the zero section in one coordinate
and \(C\) is pulled back from the other coordinates. Thus the
assertion is smooth purity in the one coordinate tensored with the
extension by zero on the others. One may check this in analytic
coordinates on rational complexes, or in \'etale coordinates on
geometric stalks, using smooth base change and the exterior product
formula for extraordinary inverse image. Hence \(z^!L_N=L_T(-1)[-2]\).
The same argument applies after earlier components have been deleted
or intersected. The proof of \eqref{terms}, now deleting only \(B\),
therefore gives terms
\begin{equation}\label{mixedterms}
 H_c^{i-r}\big((E\cap B_I)-C\big)(-r),\qquad r=|I|,
\end{equation}
for the stalk of the ordinary direct image of \(L_{N-B}\) under
\(N-B\to S\), when \(N\to S\) is proper with reduced fibre \(E\).
Compact supports occur because \(E\cap B_I\) is proper.
The same numerical bounds hold for compact supports on a variety
of dimension \(m\). Indeed in a compactification with dense open,
the extra term in degree \(t\) comes from degree \(t-1\) on a
boundary of dimension at most \(m-1\), so the proper estimates apply.

Now induct on \(n\), starting with reduced zero-dimensional schemes.
Choose a smooth dense open \(u:V\hookrightarrow X\) meeting each
component. In a compactification \(Y\) of \(X\) over \(S\), first
blow up \(Y-X\) to make its inverse image a divisor. Apply de Jong's
theorem componentwise with closed set the complement of \(V\).
On the resulting smooth model \(M\) the complement of the preimage
\(V'\) is a simple normal crossings divisor \(B+C\), where \(B\)
is the reduced inverse image of \(Y-X\). It is a union of components
because the boundary ideal was made invertible.
Put \(X'=M-B\), \(\rho:X'\to X\), \(u':V'\hookrightarrow X'\).
The trace splitting over the smooth open \(V\), followed by extension
by zero, makes \(u_!\K_V\) a summand of
\(R\rho_*u'_!\K_{V'}\) by properness and composition of direct images
with proper support. Thus \eqref{mixedterms} bounds the contribution
of \(u_!\K_V\) after \(i_s^*Rg_*\). Each space in that formula has
dimension at most \(n-r\), and also at most \(n-1\) if
\(\dim X_s<n\), by the same dominance argument as above.
The desired inequalities follow as in \eqref{fine}.
For the remaining term of the localization triangle, \(X-V\)
has dimension at most \(n-1\), so even the unimproved bound in the
induction hypothesis suffices.
\end{proof}

\paragraph{Comparison with integrality theorems.}
For a finite field, put \(Q_s=\#\kappa(s)\). A box \(A\le p,q\le B\)
with integral endpoints means precisely that
\(\alpha/Q_s^A\) and \(Q_s^B/\alpha\) are algebraic integers for the
eigenvalues here. Indeed conjugation interchanges the slopes, and
the eigenvalues are units away from the characteristic. The latter
property follows on proper varieties from the integrality bounds
for compact supports \cite[Th.~2.4 and Variante~5.1]{Zheng}, and
passes to stalks by the preceding proofs.
For the first box of Corollary~\ref{elementary}, Zheng
\cite[(2.5.1)--(2.5.4), p.~469, and Variante~5.1, pp.~482--483]{Zheng}
gives lower exponents \(0,i-n\) and upper exponents \(i,n\) on applying
\(Rg_*\) to the constant sheaf in degree zero. For quasi-finite \(g\)
with \(n\ge1\), his Proposition~4.8, p.~480, gives the lower exponent
\(i+1-n\). Thus the open-immersion box already follows. The data in
\eqref{fine} also control maps of positive relative dimension and
retain the dimensions of the individual intersections.

\section{The extra restriction at a boundary point}\label{improvement}

It suffices to study an \(n\)-dimensional component. In fact the
components of a smooth variety are disjoint, and the empty-fibre bound
of Corollary~\ref{elementary} in smaller dimension is already
\(p,q\ge i-n+2\) for \(i\ge n\). We prove a slightly more general
statement to identify where the dimension of the image enters.

\begin{proposition}\label{gain}
Let \(X\) be smooth irreducible of dimension \(n\), \(X_s=\varnothing\)
and \(s\in\overline{g(X)}\). Write \(e=n-\dim\overline{g(X)}\).
For \(i\ge n+e\), any pair in \(H_s^i(g)\) with \(p+q\le i\)
satisfies \(p,q\ge i-n+2\).
\end{proposition}

The idea is to make the entire fibre a divisor. Intersections involving
one of its components are pure. Other nonempty intersections cost at
least one more unit in each index by transversality. What remains is
the image of \(H^i(E)\). For this image we need two properties of a
projective direct image.

Let \(h:M\to S\) be projective, \(M\) smooth irreducible of dimension
\(n\), and \(\dim h(M)=n-e\). After finite extension we may treat
the geometric components of \(M\) separately. Set
\[
           F=Rh_*\K_M[n],\qquad P_k=\perH^k(F)
\]
for the middle perverse structure. The \(P_k\) are pure of weight
\(n+k\). They are semisimple and \(F\) splits as a sum of the
\(P_k[-k]\) over \(\C\) in mixed Hodge modules
\cite[(4.5.2)--(4.5.4), p.~324]{SM}. Over a finite field the same
two assertions hold after passage to the algebraic closure
\cite[5.1.14, 5.3.8, 5.4.4--5.4.6]{BBD}. We will only need
\emph{geometric} splitting.

\begin{lemma}\label{points}
For \(b\in\Z\), the pairs in the cokernel of
\[
              H^b(i_s^! F)\longrightarrow H^b(i_s^* F)
\]
come from \(H^{b-k}(i_s^*P_k)\) with \(k>b\).
\end{lemma}

\begin{proof}
Put \(C=\ptau_{\le b}F\). Perversity gives
\(H^b(i_s^*C)=H^0(i_s^*P_b)\).
The natural map \(H^b(i_s^!C)\to H^0(i_s^!P_b)\) is surjective,
as is seen after splitting \(F\). Further,
\(H^0(i_s^!P_b)\to H^0(i_s^*P_b)\) is surjective. Indeed on a simple
geometric summand supported at \(s\) it is the identity, and a
summand with other support has no quotient at \(s\), so its target
vanishes by adjunction. By naturality the image of \(H^b(i_s^*C)\)
in \(H^b(i_s^*F)\) is therefore contained in the costalk image.
The quotient by this former image injects into
\(H^b(i_s^*\ptau_{>b}F)\). Filtering by perverse truncations gives
the assertion. These maps and filtrations are defined before
forgetting Frobenius, even though the splittings used to test
surjectivity need not be.
\end{proof}

\begin{lemma}\label{supports}
For \(k>e\) every pair in every stalk cohomology group of \(P_k\)
has both indices at least \(k+1\).
\end{lemma}

\begin{proof}
On a smooth dense open of \(h(M)\) where all direct image sheaves
are locally constant and the fibres have dimension \(e\), the
perverse degree \(k\) corresponds to ordinary fibre degree \(k+e\).
This exceeds \(2e\). Hence all the supports in \(P_k\) are strictly
smaller than \(h(M)\).

\emph{Hodge indices.} Shrink \(S\) to an affine neighbourhood of
the point and embed it as a closed subvariety of a smooth affine
space \(T\). Compose \(h\) with this embedding, which preserves
perverse degrees and the stalks in question. For a Hodge module \(N\)
use its filtered right \(\mathcal D_T\)-module and put
\[
                 \nu(N)=\min\{j:F_jN\ne0\}.
\]
We use the strict support estimate from Saito's argument for
\cite[Prop.~2.6]{SK}, as stated and proved in
\cite[Prop.~25.1]{Schnell}. For a projective direct image
of a polarizable Hodge module of strict support, this index strictly
increases on every summand with support smaller than the image.
The constant module on \(M\), shifted by \(n\), has index \(-n\).
For a simple summand \(N\) of \(P_k\), polarization and the twist
convention give
\[
        \nu(\D N)=\nu(N(n+k))=\nu(N)+n+k\ge k+1
        \qquad\text{\cite[Ex.~7.3--7.4 and \S13]{Schnell}.}
\]

Here the filtration bound is needed at the point, including when
the support is singular there. To see why it survives extraordinary
restriction, factor the point inclusion in \(T\) into coordinate
hypersurfaces. For one such inclusion \(u\), defined by \(t=0\),
the filtered complex computing the two cohomology modules of \(u^!\)
on a mixed Hodge module with underlying module \(\mathcal N\) is
\[
 \big[(\Gr_0^V\mathcal N,F_\bullet)
       \xrightarrow{\ t\ }(\Gr_{-1}^V\mathcal N,F_\bullet)\big]
       \quad\text{in degrees \(0,1\)}
       \qquad\text{\cite[(30.4), p.~43]{Schnell}.}
\]
Both filtrations are induced without a shift. If \(F_j\mathcal N=0\)
for \(j<k+1\), the same is true on cohomology by strictness.
Iteration works on bounded complexes by the truncation spectral
sequence, since the condition is closed under subquotients and
extensions. Thus \(H^{-t}(i_s^!\D N)\) has this vanishing for all
\(t\). At a point \(F_j=F^{-j}\), and this group is the dual of
\(H^t(i_s^*N)\). Its first indices are at most \(-k-1\), so the first
indices of the stalk are at least \(k+1\). Conjugation gives the other
inequality.

\emph{Frobenius slopes.} Group the simple geometric summands of \(P_k\)
by their irreducible supports. This decomposition is intrinsic, since
there are no maps between simple summands of different support.
After a finite extension each group is Frobenius stable. Its
projector then descends, since morphisms of perverse sheaves over
a finite field are the Frobenius-invariant geometric morphisms
(by Hochschild--Serre and vanishing of negative Ext in the heart).
Let \(Z\)
be one support of dimension \(d\), and denote its group of summands
by \(N\). On some smooth dense open \(Z^\circ\) it is \(V[d]\) for
a lisse sheaf \(V\), and it is the intermediate extension from
there, by geometric semisimplicity. Since \(h^{-1}Z\) is a proper
closed subset of \(M\), the fibre dimension over \(Z^\circ\) is at
most \(n-1-d\) after shrinking.

For any closed \(z\in Z^\circ\), \(V_{\bar z}\) is a Frobenius
subquotient of \(H^{n+k-d}(M_{\bar z})\). Indeed the stalk spectral
sequence for perverse truncations has this term in bidegree
\((-d,k)\), as a summand of \(H^{-d}(i_z^*P_k)\), and degenerates
by geometric splitting. The proper bound therefore gives
\[
                 p,q\ \ge\ (n+k-d)-(n-1-d)=k+1.
\]
In particular \(V(k+1)\) is integral, meaning that all its Frobenius
eigenvalues at closed points are algebraic integers.

For clarity, the extension of this integrality to \(N(k+1)\) uses
only the usual construction of intersection complexes and Zheng's
2008 theorem. Choose a stratification adapted to the intermediate
extension. Add the smaller strata in descending order of dimension.
In adding strata of dimension \(d'\), take the derived open direct
image and then ordinary truncation in degrees \(\le -d'-1\)
\cite[Prop.~2.1.9 and 2.1.11, pp.~59--60]{BBD}. The formula is
canonical, hence Frobenius compatible. Each direct image preserves
integrality \cite[(2.5.1) and Variante~5.1]{Zheng}, and ordinary
truncation does too. Consequently all stalk slopes of \(N\) are at
least \(k+1\), including their conjugates. The general preservation
result for intermediate extensions also appears in Lu and Zheng
\cite[Th.~2.3, (A) to (B), and Ex.~2.11]{LZ}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gain}]
Choose \(Y\) as in Section~\ref{relative}. Blow up the closed fibre
of \(Y\to S\) before applying de Jong's theorem to its boundary.
This is an isomorphism over \(X\). The fibre ideal becomes invertible
and stays so on the dominant alteration. On the resulting smooth
model each component of the reduced fibre \(E\) is therefore a
component of \(D\). The map \(h:M\to S\) is projective, with image
of dimension \(n-e\). We use the trace splitting of
Proposition~\ref{interpolate} and work on this model.

For \(r>0\) in \eqref{terms}, if \(I\) includes a divisor contained
in \(E\), then \(E_I=D_I\) is smooth proper. Its contribution has
weight \(i+r>i\). Otherwise transversality with every component of
\(E\) gives \(m_I\le n-r-1\), and \eqref{fine} gives
\[
                      p,q\ge i-n+r+1\ge i-n+2.
\]
It remains to consider the image of \(H^i(E)\). Write \(b=i-n\).
This image factors through the cokernel of Lemma~\ref{points},
since \(H^i(E)=H^b(i_s^*F)\) by proper base change and the restriction
map from \(F\) has target \(R(hv)_*\K_{X'}[n]\). The latter is a
direct image from \(S-\{s\}\), so its costalk at \(s\) is zero by
adjunction. Now \(k>b\ge e\) in the lemma. Lemma~\ref{supports}
gives \(p,q\ge k+1\ge i-n+2\), as required.
\end{proof}

For the open immersion \(j\) in Theorem~\ref{main}, \(e=0\).
Together with Corollary~\ref{elementary} this proves all the
necessary conditions.

\section{Realizing the pairs}\label{examples}

In what follows a pair in degree \(i\) and dimension \(n\) on an open
immersion refers to its stalk at the specified boundary point. Under
products of pointed open immersions the pairs, degrees and dimensions
add. This follows from the K\"unneth isomorphism for the stalks.
Indeed the exterior product formula for proper-support direct images
gives the one for ordinary direct images by duality. In the complex
case one can also test the mixed Hodge module comparison on products
of small balls. Taking a product with the identity of affine space
increases dimension without changing the stalk. Over finite fields we
take a common finite extension as necessary and fix a valuation on
\(\overline\Q\) above the characteristic throughout each construction.

We will use products of curves to obtain a first index \(\epsilon\)
in \([0,1)\). Over \(\C\) take \(\epsilon=0\). Over a finite field
allow any rational \(\epsilon\) in that interval.

\begin{lemma}\label{curves}
Given an integer \(t\ge0\), with \(\epsilon=0\) if \(t=0\), there is
a smooth projective \(t\)-fold \(A\) with pair
\((\epsilon,t-\epsilon)\) in \(H^t(A)\). It can be taken to be a
product of \(t\) curves, over a finite extension if necessary.
\end{lemma}

\begin{proof}
A point handles \(t=0\). Over \(\C\) take elliptic curves.
In characteristic \(p_0>0\), it suffices to find a smooth projective
curve with any prescribed rational slope \(\epsilon\) in \(H^1\),
using slope zero on the other factors. Put
\(\min(\epsilon,1-\epsilon)=u/v\) with integers \(v>0,\ u\ge0\).
The roots of
\[
                        T^2-p_0^u T+p_0^v
\]
are Weil \(p_0^v\)-numbers of weight one, since they are conjugate
nonreal algebraic integers of modulus \(p_0^{v/2}\).
Their normalized slopes are \(u/v,1-u/v\) by the Newton polygon.
By Honda--Tate \cite[Part I, Ths.~8--9]{WM} both occur on \(H^1\)
of an abelian variety over \(\F_{p_0^v}\).
For an abelian variety of dimension \(m>1\) take a smooth curve
cut by \(m-1\) general hyperplanes over the algebraic closure, and
descend it to a finite extension. Restriction on \(H^1\) is injective
because its composite with the Gysin map is cup product by the
\((m-1)\)-st power of the hyperplane class, an isomorphism up to
twist by hard Lefschetz \cite[Th.~4.1.1]{Weil}. Normalized slopes
are unchanged by the extension.
\end{proof}

\subsection{Cones and classes near the top degree}

For a projective variety \(Z\) with very ample line bundle \(L\),
take the open immersion of the punctured affine cone into the affine
cone at its vertex. The stalk \(H^i\) sits in the exact sequence
\begin{equation}\label{gysin}
 H^i(Z)\longrightarrow H^i\longrightarrow H^{i-1}(Z)(-1)
           \xrightarrow{\ -c_1(L)\ } H^{i+1}(Z).
\end{equation}
Indeed the total space of \(L^{-1}\) maps properly to the cone, is
an isomorphism off the vertex and has zero section \(Z\) over it.
Apply localization at the zero section and pull back to that section,
using proper base change. Purity for this section holds even for
singular \(Z\), by smooth purity for the line bundle projection and
composition of extraordinary inverse images. The resulting self-intersection
map is cup product with the Euler class of \(L^{-1}\).
This computes the actual stalk in both theories.

For integers \(s\ge1,\ t\ge0\) and \(\epsilon\) as in
Lemma~\ref{curves}, take \(Z=A\times\PP^{s-1}\) with an exterior product
polarization. This gives
\begin{equation}\label{topblock}
 \begin{split}
 \text{pair }&(s+\epsilon,s+t-\epsilon),\\
 \text{degree }&2s+t-1,\qquad \text{dimension }s+t.
 \end{split}
\end{equation}
In fact the pair from \(A\) tensored with top cohomology on
\(\PP^{s-1}\) is killed by the Chern class. The projective space
factor is in top degree, and \(H^{t+2}(A)\) has both indices at
least two, whereas the first index after cup product on \(A\)
would be \(1+\epsilon<2\). This argument applies on graded Hodge
pieces or generalized eigenspaces. The twist in \eqref{gysin} now
gives \eqref{topblock}. The case \(s=1,\ t=0\) gives \((1,1)\)
in degree and dimension one.

\subsection{Prescribing a small first index}

The next construction is needed when the degree exceeds the weight.
A sphere in the dual complex supplies cohomological degree without
changing the weight. Taking a product with \(A\) \emph{inside} the
exceptional divisor is important for obtaining the required dimension.

\begin{lemma}\label{lowblock}
For \(t,\epsilon\) as in Lemma~\ref{curves} and any integer \(r\ge0\)
there is a smooth dense open of dimension \(r+t+1\) with pair
\((\epsilon,t-\epsilon)\) in degree \(r+t\) at a boundary point.
\end{lemma}

\begin{proof}
For \(r=0\) use the punctured cone over \(A\). The preceding map into
\(H^t(A)\) in \eqref{gysin} comes from \(H^{t-2}(A)(-1)\), which
cannot affect a first index below one.

For \(r>0\), let \(D_r\) be the union of the \(r+2\) coordinate
hyperplanes of \(\PP^{r+1}\). Put
\[
          V=\PP^{r+1}\times A,\qquad D=D_r\times A .
\]
Then \(H^{r+t}(D)\) has the desired pair. Indeed the nerve of
\(D_r\) is the boundary of the \((r+1)\)-simplex. The alternating
resolution by the intersections of components gives
\[
 E_1^{a,b}=\bigoplus_{|I|=a+1} H^b((D_r)_I)
                    \ \Longrightarrow\ H^{a+b}(D_r).
\]
It is exact as a resolution of constants since on each stalk one
has the augmented simplex of components through that point.
The rows are pure of weight \(b\), so all differentials after
\(d_1\) vanish. The row \(b=0\) gives the cohomology of the nerve,
hence a copy of \(\K(0)\) in weight zero of degree \(r\).
Now use K\"unneth and Lemma~\ref{curves}.

We realize \(D\) over a vertex and resolve the total space by the
local blow-ups of Koll\'ar \cite[Lemma~16, pp.~63--64]{Kol}.
We give the construction since we need control of every stratum
in both characteristics. Choose a very ample bundle \(L\) on \(V\)
such that \(\mathcal O_V(D)\otimes L\) is very ample. Write \(s_D\)
for a defining section of \(D\) and choose a section \(g\) of
\(\mathcal O_V(D)\otimes L\) whose zero divisor is smooth and
transverse to all strata of \(D\). Such hyperplanes form a nonempty
open by Bertini applied to each smooth intersection, so they exist
over a finite extension in the finite-field case. In the total
space of \(L^{-1}\), with tautological vector \(z\), put
\[
                              M_0=\{s_D=zg\}.
\]
It maps properly to the affine cone of \((V,L)\). Write \(Y\) for
its reduced image and \(y\) for the vertex. Off \(z=0\) the map is
an isomorphism onto \(X=Y-\{y\}\). The fibre over \(y\) is \(D\).
Over \(g\ne0\) the equation defines a graph and the part over
\(g=s_D=0\) has strictly smaller dimension. Hence the graph is dense
and \(Y\) has dimension \(r+t+1\).
Where \(g=0\) on \(D\), choose local coordinates for its vanishing
and for the components of \(D\), absorbing units. The equation there
is
\begin{equation}\label{local}
               x_1\cdots x_j=z u,\qquad D=\{z=0\}
\end{equation}
with further smooth coordinates suppressed. This proves smoothness
off \(z=0\).

Blow up the successive transforms of the components of \(D\) in
a fixed order. The two charts for blowing up \((x_j,z)\) in
\eqref{local} are
\[
 \begin{array}{ll}
 x_j=zv, & v x_1\cdots x_{j-1}=u,\\
 z=x_jv, & x_1\cdots x_{j-1}=v u .
 \end{array}
\]
The first is smooth with only the divisor \(z=0\).
In the second \(x_j\) is a free coordinate, its zero locus gives the
processed component and the remaining components are \(v=x_l=0\)
for \(l<j\). Induction gives a smooth model \(M\), isomorphic over
\(X\), with simple normal crossings fibre \(D'\). There is one
component above each component of \(D\), and each intersection
\(D'_I\) maps birationally onto \(D_I\). To check the last assertion,
away from \(g=0\) all these blow-ups are isomorphisms. No component
of an intersection is confined over \(g=0\). Indeed, in the first chart
the only new boundary equation is \(z=0\) and \(u\) is a product
of free coordinates there. In the second chart the same assertion
follows by induction, with the processed coordinates independent.
Each nonempty \(D_I\) is a projective space times \(A\), hence
irreducible. This proves the claimed correspondence of strata.

On smooth proper varieties a proper birational pullback induces
isomorphisms on the pieces with first index below one. Indeed
restriction to a common dense open is such an isomorphism on both
sides. Cohomology with supports in the complement has both indices
at least one, by stratifying the complement into smooth locally
closed sets of positive codimension and using purity and localization.
Here ordinary cohomology of a smooth stratum has nonnegative indices
by Deligne's bounds or Corollary~\ref{elementary} over a point.
For Hodge structures take \(\Gr_F^0\) on weight pieces, and for
Frobenius take the sum of generalized eigenspaces of slope below one.
These operations are exact. Comparing the alternating resolutions
of \(D\) and \(D'\) therefore preserves all such pieces. The
comparison is induced by pullback on corresponding intersections,
compatible with every restriction map. Finally the map
\[
                         H^{r+t}(D')\longrightarrow H^{r+t}
\]
preserves them isomorphically as well. In the successive localization
sequences of \eqref{terms}, every nonempty intersection carries a
positive twist \((-|I|)\) in both adjacent degrees, so neither the
kernel nor the cokernel can contain these pieces. The pair found on
\(D\) thus occurs in the required stalk.
\end{proof}

\subsection{All dimensions and degrees}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Interchange the coordinates if necessary so that \(p\le q\).
Write
\[
    w=p+q,\quad P=\lfloor p\rfloor,\quad Q=\lceil q\rceil,\quad
    \epsilon=p-P,\quad t=Q-P.
\]
Then \(P+Q=w\) and \(q=Q-\epsilon\).
If \(t=0\), the order \(p\le q\) forces \(\epsilon=0\).

Suppose first \(w>i\). Let \(d=w-i\). As \(Q\le i\),
\(1\le d\le P\). Use \eqref{topblock} with \(s=P-d+1\)
and take its product with \(d-1\) copies of the punctured affine
line at zero. The resulting pair is \((p,q)\) in degree
\(2P+t-d=i\) and dimension \(Q\le n\).

Suppose \(w\le i\) and \(P=0\). The box forces \(i<n\).
Lemma~\ref{lowblock} with \(r=i-w,\ t=w\) works in dimension
\(i+1\le n\).

Finally let \(w\le i\) and \(P\ge1\). Take \eqref{topblock} with
\(s=P\), in degree \(w-1\) and dimension \(Q\). Multiply it by
Lemma~\ref{lowblock} with indices \((0,0)\) and \(r=i-w+1\).
The dimension used is
\[
                  Q+i-w+2=i-P+2.
\]
It is at most \(n\) for \(i<n\), and for \(i\ge n\) this is exactly
the requirement \(P\ge i-n+2\). In each case add an affine factor
to reach dimension \(n\). This proves sufficiency for smooth opens.

When smoothness is dropped, the only missing pairs have \(i\ge n\),
\(w\le i\) and \(P=i-n+1\ge1\). Save one dimension by putting
\(D_r\), \(r=i-w+1=n-Q\ge1\), into the projective base of the
punctured cone. Namely take
\[
                      Z=D_r\times A\times\PP^{P-1}
\]
with exterior product polarization. This has dimension \(n-1\).
The weight-zero class in \(H^r(D_r)\) used in Lemma~\ref{lowblock}
is killed on graded pieces by the hyperplane class, since both
indices of \(H^{r+2}(D_r)\) are at least two. Tensor it with the
class from \(A\) and the top class of \(\PP^{P-1}\). The other
two Chern class contributions vanish for the same reasons as in
\eqref{topblock}. Thus the kernel in \eqref{gysin} has the required
pair in degree \(i-1\) after the twist, since \(r+t+2P-2=i-1\).
It lifts to the stalk in degree \(i\). The punctured cone is singular
along the preimage of the crossings of \(D_r\), as required for these
pairs.
\end{proof}

\end{document}